\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\I}{\mathbf1}
\newcommand{\dd}{\,d}
\newcommand{\law}{\Rightarrow}
\title{Permanent root leadership in a percolated random recursive tree}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Retain each edge of a growing random recursive tree independently
with probability $p$. We show that the probability that the root
component is among the largest at every step is asymptotic to
$C(p/(2\pi))^{1/(2e)}\exp(-1/(ep))$ as $p$ decreases to zero.
The constant $C\in(0,1)$ is the limiting probability of permanent
leadership given eventual leadership. We express it as a negative
moment of a conditional Brownian supremum functional. The proof
conditions on the terminal weight of the root in a Yule embedding
and controls temporary leads by rivals across the entire history.
\end{abstract}



\section{Introduction}

Starting from vertex $1$, attach each vertex $n\ge2$ to a uniform
earlier vertex and retain its edge with probability $p\in(0,1)$.
All choices are independent. Write $R_n$ for the size of the component
of $1$ and $M_n$ for the largest component size after step $n$.
Define
\[
 \rho(p)=\PP(R_n=M_n\text{ for every }n),\qquad
 \theta(p)=\lim_{n\to\infty}\PP(R_n=M_n).
\]
A tie preserves leadership. At $p=0$ the root always leads, yet both
probabilities vanish as $p\downarrow0$, as shown by
Zheng \cite[Theorems~1.1 and~1.2]{Zheng}.
Baur and Bertoin \cite[Theorem~4]{BaurBertoin} identified the scale
$n^p/(ep)$ of the largest components when $p\to0$ and $p\log n\to\infty$,
with Poisson exceedance limits if also $p\log n\ge\log\log n$ eventually.
Their estimates concern a single observation size. For permanent leadership,
even a rival that ultimately falls behind can disqualify the root.

Put $b=b(p)=\Gamma(1+1/p)^p$. For independent standard Brownian
motions $B_0,B$, let $\E_B$ integrate over $B$ with $B_0$ fixed and put
\begin{equation}\label{K}
 K(B_0)=\E_B\exp\left(\sup_{u\ge0}
 \{\sqrt e\,[B(u)-B_0(u)]-(e-1)u\}\right).
\end{equation}

\begin{theorem}\label{main}
Almost surely $1<K(B_0)<\infty$. As $p\downarrow0$,
\[
 e^b\rho(p)\longrightarrow C=\E[K(B_0)^{-1/e}]\in(0,1),
 \qquad
 \rho(p)\sim C\left(\frac{p}{2\pi}\right)^{1/(2e)}e^{-1/(ep)}.
\]
\end{theorem}

\begin{corollary}\label{cor}
Let $\mathcal E_p=\{R_n=M_n\text{ for all sufficiently large }n\}$.
Then $\theta(p)=\PP(\mathcal E_p)$ for $0<p<1$ and, as $p\downarrow0$,
\[
 \theta(p)\sim e^{-b},\qquad
 \PP(R_n=M_n\text{ for every }n\mid\mathcal E_p)\longrightarrow C.
\]
\end{corollary}

The fixed-$p$ identity also follows from the stabilization argument
in \cite[Remark~1.4]{Zheng}. We give a direct maximal inequality proof.

In the Yule embedding, a rival born at time $s$ has terminal weight
above $b$ with probability $\exp(-b e^{ps})$. Against birth density
$e^s$ this tail integrates to one on $\R$, with most mass near $ps=1$.
Conditioning the root weight to lie near $b$ introduces a random
factor in that density. We show that temporary leads arise on the
scale $e^{-pt}=O(p)$, where the competing paths have Brownian limits.
All rivals face the same root fluctuations, hence the conditioning in
\eqref{K}.

\section{Conditioning on the root}

Give each immortal individual independent Poisson clocks of rates
$p,1-p$ for births of clones and of new types, respectively. In
birth order this gives uniform parents and independent edge decisions,
with types equal to components. Total size jumps from $k$ to $k+1$
at rate $k$. The independent holding times sum to infinity almost
surely by divergent total mean and summable variances. Loss means
a strict rival lead at a finite time.

A rate-$p$ Yule process from one admits the representation
(cf.~\cite{Waugh})
\begin{equation}\label{yule}
 Y(a)=1+N(W(e^{pa}-1)),\qquad W\sim{\rm Exp}(1),
\end{equation}
with $N$ an independent unit Poisson process. Given the history to
age $a$ with $Y(a)=k$, the likelihood is proportional to
$W^{k-1}e^{-W(e^{pa}-1)}$. The posterior is gamma of shape $k$
and rate $e^{pa}$, giving probability $e^{-pkh}$ of no birth in
the next $h$ time units, as required. Thus $e^{-pa}Y(a)$ is the
posterior mean and tends to $W$ by the Poisson strong law. Mixing
the count gives
\begin{equation}\label{geom}
 \PP(Y(a)>j)=(1-e^{-pa})^j,\qquad j=0,1,\ldots
\end{equation}
with zeroth power one.

Under $\PP_w$ fix the root limit at $w>0$, so its size is
$R(t)=1+N_0(w(e^{pt}-1))$. Independently of the unit Poisson
process $N_0$, take a Poisson random measure $\Pi$ on triples
$(s,\ell,m)$ of intensity $\dd s\dd\ell\,\nu(dm)$, $s,\ell>0$,
where $\nu$ is the law of $m=(W,N)$ in \eqref{yule}. Writing $Z$
for total size, accept a fresh type of size $Y_m(t-s)$ for $t\ge s$
when
\begin{equation}\label{accept}
 \ell\le(1-p)Z(s-).
\end{equation}
Revealing clone paths only to current ages gives birth rates
$wp e^{pt}$, $p(Z-R)$ and $(1-p)Z$ for root clones, other clones
and new types, using pre-birth sizes. Indeed acceptance uses only
past sizes and each new mark is independent of the past. Mixing
over the exponential root limit therefore recovers the original law.
The total intensity and a mean bound are
\begin{equation}\label{mean}
 \lambda(t)=Z(t-)-pR(t-)+wp e^{pt},\qquad
 \E_w Z(t)\le e^t(1+wp/(1-p)).
\end{equation}
Stopping at size $n$ and applying Gronwall to $\lambda\le Z+wp e^{pt}$
gives this bound for the stopped size. Dividing by $n$ proves
nonexplosion, justifying passage to the limit.

Alternatively reveal the root path initially and marks fully at
arrival. The threshold in \eqref{accept} remains predictable with
independent future Poisson increments. Compensation gives for
measurable $f\ge0$
\begin{equation}\label{comp}
 \E_w\sum_{\rm accepted}f(s,m)
 =(1-p)\int_0^\infty \E_w Z(s-)\int f(s,m)\nu(dm)\dd s .
\end{equation}
For $H_p(w)$ the conditional probability of permanent leadership,
mixing and Stirling's formula give
\begin{equation}\label{mix}
 e^b\rho(p)=\int_{-b}^\infty e^{-x}H_p(b+x)\dd x,\qquad
 b=\frac1{ep}+\frac1{2e}\log\frac{2\pi}p+o(1).
\end{equation}
Until Section~\ref{mixing} take $w=b+x$ for fixed real $x$, so
$pw\to1/e$. Constants $C_x$ may vary.

\begin{lemma}\label{pop}
For fixed $T\ge0$, $A_{p,T}=e^{-T}Z(T)\law A_T=e^{-T}D(T)$, where
$D$ starts at one with rates $k+1/e$ at size $k$. As $T\to\infty$,
$A_T\law A\sim{\rm Gamma}(\alpha,1)$, $\alpha=1+1/e$. For $\delta>0$,
\begin{equation}\label{uniform}
 \lim_{T\to\infty}\limsup_{p\downarrow0}
 \PP_w\left(\sup_{s>T}|(1-p)e^{-s}Z(s-)-A_{p,T}|>\delta\right)=0.
\end{equation}
\end{lemma}

\begin{proof}
Up to $T$, chains of rates $(1-p)k+wp$ and $k+wp e^{pT}$ bound
$Z$ from below and above. Use common Poisson levels below each
rate and choose the middle jump category proportionally to its
three rates. This reproduces the law of $(Z,R)$.
Ordered rates at equal sizes preserve order. Both
chains converge at $T$ to $D(T)$ by convergence of each finite
sum of exponential holding times to a continuous law. The generating
function of $D(T)-1$ is
$[e^{-T}/(1-(1-e^{-T})z)]^\alpha$, as differentiation verifies
the forward equations for rates $j+\alpha$ from zero. Taking
$z=\exp(-h e^{-T})$ gives limiting Laplace transform $(1+h)^{-\alpha}$.

By \eqref{mean} the martingale part of $e^{-s}Z(s)$ after $T$ has
expected quadratic variation
$\int_T^\infty e^{-2s}\E_w\lambda(s)\dd s\le C_x e^{-T}$.
The expected integral of the absolute drift
$e^{-s}|wp e^{ps}-pR(s-)|$ is at most $C_x e^{-T/2}$ since
$\E_w R(s)=1+w(e^{ps}-1)$ and $p\le1/2$ eventually. Doob's and
Markov's inequalities control the supremum including left limits,
and $p\E_w A_{p,T}=O_x(p)$, proving \eqref{uniform}.
\end{proof}

For a mark born at $s$ put $z=ps$, $v=e^z$, $q=e^{-pt}$.
By \eqref{yule}, $X_s(t)=qY_m(t-s)$, $t\ge s$, is the conditional
mean of $V_s=W/v$ given its size history under $\nu$. This limit has
exponential rate $v$.

\begin{lemma}\label{levels}
For $h>0$,
\[
 J_p(h)=\int_{\R}e^{s-hv}\dd s=(b/h)^{1/p}.
\]
Uniformly for bounded $y$, $J_p(b+y)\to e^{-ey}$ and the normalized
integrand concentrates at $z=1$. For fixed $T\ge0,M>0$, the measures
\begin{equation}\label{mu}
 \mu_p=\I_{\{s>T,\ |y|\le M\}} e^s v e^{-(b+y)v}\dd s\dd y
\end{equation}
in coordinates $(z,y)$ converge weakly to
$\delta_1(dz)\I_{\{|y|\le M\}}e\,e^{-ey}\dd y$.
\end{lemma}

\begin{proof}
Substituting $v=e^{ps}$ gives $\Gamma(1/p)/(p h^{1/p})$ with
normalized gamma law of shape $1/p$, rate $h$. Multiplying by $v$
gives mass $J_p(h)/(ph)$ and increases the shape by one. At $h=b+y$
both means tend to $e$ and variances to zero uniformly, while
$-p^{-1}\log(1+y/b)\to-ey$ by \eqref{mix}. The last claim follows by
testing against bounded continuous functions since $pT\to0$.
\end{proof}

\section{Excluding early losses}

For $U>0$ with $pU<1$ let $t_U=p^{-1}\log(1/(pU))$.

\begin{lemma}\label{early}
$\displaystyle\lim_{U\to\infty}\limsup_{p\downarrow0}
 \PP_w(\text{a loss by }t_U)=0$.
\end{lemma}

\begin{proof}
We use deterministic lower bounds on the root and account for
their failure separately. By \eqref{mean}--\eqref{comp} we can
integrate rival test probabilities against $C_x e^s\dd s$ to bound
expected counts.

\smallskip\noindent\emph{Small $pt$.}
Take $c=1/(4e)$, so $wp\ge2c$ eventually. Up to fixed $T>0$ a
loss requires a nonroot clone birth, of probability at most
$p\int_0^T\E_w Z(s)\dd s=o(1)$. For $d=2^jT$, $j\ge0$, $R(d)-1$
is Poisson of mean at least $2cd$, hence below $cd$ with probability
at most $2/(cd)$ by Chebyshev. Otherwise loss in $[d,2d]$ requires
a rival larger than $1+cd$ at $2d$. Choose $\eta>0$ with
$2+c\log(2\eta)<-1$. For $d\le\eta/p$ the expected count is at most
$C_x e^{2d}(2\eta)^{cd}\le C_x e^{-d}$ by \eqref{geom}, since
$1-e^{-2pd}\le2\eta$ and $\lfloor1+cd\rfloor\ge cd$. Sum over blocks
and send $T\to\infty$ after $p\downarrow0$ to handle $pt\le\eta$.

\smallskip\noindent\emph{Compact positive $pt$.}
For $L(a)=-\log(1-a)$, $L(1)=\infty$, we claim
\begin{equation}\label{gap}
 (e^r-1)L(e^{z-r})/e>z,\qquad 0\le z\le r,\quad r>0.
\end{equation}
The endpoints are immediate. The ratio $L(e^{z-r})/z$ diverges
at both ends. At a minimum, putting $d=e^{z-r}/(1-e^{z-r})$,
differentiation gives ratio $d$ and $z=\log(1+d)/d$. Thus
$(e^r-1)d=(1+d)e^z-d>e$ provided
$g(d)=\log(1+d)-d\log((e+d)/(1+d))>0$. Indeed $g(0)=g'(0)=0$,
\[
 g'(d)=\frac e{e+d}-\log\frac{e+d}{1+d}\to0,\qquad
 g''(d)=\frac{e(e-2)-d}{(e+d)^2(1+d)},
\]
so $g'$ increases then decreases to zero.

For fixed $r_1>\eta$ cap $L$ at $J>er_1/(e^\eta-1)$. The capped
gap in \eqref{gap} has positive minimum on $\eta\le r\le r_1$,
$0\le z\le r$ by continuity. Thus for small $\epsilon,\kappa>0$
and each interval $[a,d]$ of a sufficiently fine fixed partition
of $[\eta,r_1]$,
\[
 H=(1-\epsilon)(e^a-1)/(ep),\qquad
 pH\min(L(e^{z-d}),J)\ge z+\kappa\quad(0\le z\le d).
\]
Indeed the cap makes the perturbation from $r=d$ uniformly small.
With probability tending to one $R(a/p)\ge H$ at all left endpoints
by Poisson concentration. Loss then requires a rival exceeding $H$
at $d/p$. By \eqref{geom} its probability at birth parameter $z$
is at most $\exp\{J-(z+\kappa)/p\}$ using $\lfloor H\rfloor\ge H-1$
and the cap. Integration gives at most $C_x(d/p)e^{J-\kappa/p}$
per interval.

\smallskip\noindent\emph{Small $q$.}
Take small fixed $a_0>0$ and $r_1=-\log a_0>\eta$. Cover
$pU\le q\le a_0$ by blocks $a\le q\le1.1a$,
$a=pU(1.1)^j\le a_0$, $j\ge0$. Throughout each block
\[
 qR(t)\ge h_a=w(1-1.2a)
\]
except with probability at most $C_x/(wa)$. Indeed the mean is
$q+w(1-q)$, so failure requires
$\sup_{r\le w/a}|N_0(r)-r|\ge w/11$. Doob's second moment bound
gives the claim, costing $O_x(1/U)$ in total.

Under this bound loss requires some $X_s$ to exceed $h_a$ by
$t_a^*=p^{-1}\log(1/a)$. For $s<t_a^*$ let
$D_a(v)=L(av)/a\ge v(1+av/2)$. By \eqref{geom}, for $r\ge0$,
\[
 \PP_\nu(X_s(t_a^*)>r)
 =\exp\{-\lfloor r/a\rfloor L(av)\}\le e^{-(r-a)D_a(v)}.
\]
Doob's inequality for the submartingale $(X_s-h_a+1)_+$ and
integration from $h_a-1>0$ give
\begin{equation}\label{block}
 \PP_\nu\left(\sup_{s\le t\le t_a^*}X_s(t)>h_a\right)
 \le \E_\nu(X_s(t_a^*)-h_a+1)_+
 \le \frac{e^{-(h_a-1-a)D_a(v)}}{D_a(v)} .
\end{equation}
Birth exactly at the endpoint has zero intensity.

For $z\ge0.95$, choose $\gamma>0$ and $a_0$ so that
$(1-1.2a_0)e^{0.95}/2>1.2+\gamma$. Then $(1-1.2a)(1+av/2)\ge1+\gamma a$ uniformly.
Using $h_a-1-a\ge(w-3)(1-1.2a)$ and $D_a(v)\ge1$, integration of
\eqref{block} costs at most
\[
 C_x J_p((w-3)(1+\gamma a))\le C_x e^{-c_1 a/p}
\]
by Lemma~\ref{levels}, since $J_p(w-3)$ stays bounded and
$\log(1+\gamma a)\ge c_1 a$ for some $c_1>0$. On $[0,0.95]$,
$e^z/e-z$ has positive minimum. Shrink $a_0$ so
$(1-1.2a_0)e^z/e-z$ still does. Since $p(w-3)\to1/e$,
$s-(h_a-1-a)D_a(v)\le-c_2/p$ there for some $c_2>0$. This costs
$O_x(p^{-1}e^{-c_2/p})$ per block over $O_U(1+|\log p|)$ blocks.
The remaining sum $C_x\sum_{j\ge0}e^{-c_1 U(1.1)^j}$ tends to zero
as $U\to\infty$.
\end{proof}

\section{Late trajectories and truncation}

Fix $U>0$. For $0<u\le U$ put $t(u)=p^{-1}\log(1/(pu))$ and
\[
 F_{0,p}(u)=puR(t(u))-b,\qquad
 F_{s,p}(u)=X_s(t(u))-b\quad(t(u)\ge s).
\]
Use limits $x,V_s-b$ at zero. A strict lead there implies one
at finite time. Strict leads are measurable by testing at rational
times using right continuity in forward time.

\begin{lemma}\label{paths}
Jointly with $A_{p,T}\law A_T$ for fixed $T$,
\[
 F_{0,p}(u)\law x+B_0(u)/\sqrt e-u/e,
\]
with $B_0$ independent of $A_T$. For finitely many auxiliary marks
with mutually independent Poisson noises, independent of the population,
prescribed $ps\to1$ and $V_s=b+y$, $y\to y_*$, the joint limits include
\[
 F_{s,p}(u)\law y_*+B(u)/\sqrt e-u
\]
with mutually independent Brownian motions, independent of $(A_T,B_0)$.
Convergence is in Skorokhod space reading $u$ from $U$ down to zero.
\end{lemma}

\begin{proof}
Write $V=b+y$, taking $V=w,v=1$ for the root. Since $W=Vv$,
each path has the form
\[
 y+pu-puVv+uD_p(pV/u-p^2Vv),\qquad D_p(r)=p[N(r/p^2)-r/p^2].
\]
On compact intervals $D_p$ converges to Brownian motion. Independent
increments of length $h$ have characteristic exponent
$h(e^{i\xi p}-1-i\xi p)/p^2\to-h\xi^2/2$ and fourth moment
$3h^2+p^2h$. Doob's fourth moment inequality on mesh intervals
and summation bound the probability of uniform linear interpolation
error above $\epsilon$ by $O_\epsilon(h+p^2)$ on each fixed compact.
First pass to the grid limit, then let $h\downarrow0$.

On $d\le u\le U$, $d>0$, the arguments of $D_p$ converge uniformly
to $1/(eu)$. Thus the noise tends to $u\widehat B(1/(eu))$,
centered Gaussian with covariance $\min(u,u')/e$. On $r/2\le u\le r$,
$r=2^{-j}d$, $j\ge0$, the noise is bounded in absolute value by
$r\sup_{h\le c/r}|D_p(h)|$ since $pV$ stays bounded. By Doob's
inequality and $\E D_p(h)^2=h$ the probability of exceeding
$\epsilon$ is $O(r/\epsilon^2)$, summing to $O(d/\epsilon^2)$.
The deterministic terms differ from $y$ by $O(d)$ there. This extends
convergence to zero, with the stated drifts since $pV\to1/e$.

Only $\Pi$ through $T$ and $N_0$ through $w(e^{pT}-1)=O_T(1)$
enter $A_{p,T}$. In the root trajectory replace this initial Poisson
segment by an independent copy keeping later increments. The new
path is independent of $A_{p,T}$ and differs uniformly by at most
$pU$ times the two initial counts combined, hence by $o_{\PP_w}(1)$.
Lemma~\ref{pop} gives the assertion.
\end{proof}

Independent random lists of $(ps,y)$ converging in law with limiting
$ps=1$ are also allowed, jointly with the parameters. Couple them
to converge almost surely, then apply the deterministic result and
bounded convergence to bounded continuous tests. Eventually $s\le t_U$
in this coupling. For convergence alone extend paths constantly
before birth. Continuous limits give joint convergence of infima
and suprema of differences.

Let $L_p(U)$ mean no loss on $[t_U,\infty)$ and $L_p(0)$ the
terminal test $V_s\le w$ for every accepted rival. Write $L_p(U,T,M)$
for either test restricted to accepted rivals with $s>T$, $|V_s-b|\le M$.

\begin{lemma}\label{cut}
For fixed $U\ge0$,
\[
 r_M(U)=\sup_{T\ge0}\limsup_{p\downarrow0}
 \PP_w(L_p(U,T,M)\setminus L_p(U))\longrightarrow0
 \quad(M\to\infty).
\]
\end{lemma}

\begin{proof}
For $U=0$, $M>|x|$, omitted violations have $V_s>b+M$ or
$s\le T$, $V_s>w$. By \eqref{mean}--\eqref{comp} their expected
count is at most $C_x(J_p(b+M)+e^{T-w})$, sufficient by Lemma~\ref{levels}.

For $U>0$ fix $M>H>0$ and take $p$ small so $b>M$, $h=b-H>1$. By Lemma~\ref{paths} the
limsup probability of $qR(t)$ dropping below $h$ after $t_U$ tends
to zero as $H\to\infty$. Otherwise loss requires a rival to hit
$[h,\infty)$ in normalized size. For a proposed mark let
$\tau=\inf\{t\ge\max(s,t_U):X_s(t)\ge h\}$. This is a stopping
time in its size filtration since paths decrease between isolated
upward jumps. Doob's inequality for $(X_s-h+1)_+$ on finite horizons
and conditional Jensen give
\begin{equation}\label{hit}
 \PP_\nu(\tau<\infty)\le\E_\nu(V_s-h+1)_+
 =v^{-1}e^{-(h-1)v}.
\end{equation}
Thus \eqref{comp} bounds the expected count by $C_x J_p(h-1)=O_{x,H}(1)$,
and the part born by fixed $T$ by $C_x e^{T-h+1}\to0$.

At finite $\tau$, conditional on its history, the rival's limit is
distributed as $e^{-p\tau}$ times a sum of $Y_m(\tau-s)$ independent
unit exponentials by the strong Markov and branching
properties and \eqref{yule}.
Its mean is $X=X_s(\tau)$ and variance $e^{-p\tau}X$. Since
$e^{-p\tau}\le pU$, Chebyshev bounds the conditional probability of $V_s<b-M$ by
\[
 \frac{pU X}{(X-b+M)^2}\le\frac{pU h}{(M-H)^2},
\]
by monotonicity for $X\ge h$. Multiplying \eqref{hit} by this bound
before applying \eqref{comp} bounds the limsup expected number of
low-weight hits by $O_{x,H}(U/(M-H)^2)$. The expected number above
$b+M$ is at most $C_x J_p(b+M)\to C_x e^{-eM}$. All limsup bounds
are independent of fixed $T$. Send $M\to\infty$ then $H\to\infty$.
\end{proof}

\section{Conditional leadership}

For $U\ge0$ put
\[
 S_U=\sup_{0\le u\le U}\{(B(u)-B_0(u))/\sqrt e-(1-1/e)u\},
 \qquad K_U=\E_B e^{eS_U}.
\]
Thus $K_0=1$ and $K_U\uparrow K(B_0)$. Write $Q_p(w)=\PP_w(L_p(0))$.

\begin{proposition}\label{cond}
For each real $x$, as $p\downarrow0$,
\[
 H_p(b+x)\to\E(1+e^{-ex}K(B_0))^{-\alpha},\qquad
 Q_p(b+x)\to(1+e^{-ex})^{-\alpha}.
\]
\end{proposition}

\begin{proof}
Fix $U\ge0$, $T,M,\delta>0$ and take $b>M$. Let $G_p(s,m)$ indicate a strict
lead over the root at some $t\ge\max(s,t_U)$, using instead
$\I_{\{V_s>w\}}$ for $U=0$. Define
\[
 I_p=\int_T^\infty e^s\int\I_{\{|V_s-b|\le M\}}G_p(s,m)\nu(dm)\dd s.
\]
Set $a_-=(A_{p,T}-\delta)_+$ and $a_+=A_{p,T}+\delta$.
Condition on the entire root path and $\Pi$ through $T$. The future
Poisson measure is independent of this information. Replacing \eqref{accept} after
$T$ by $\ell\le a_\pm e^s$ gives conditional probabilities
$\exp(-a_\pm I_p)$ of no qualifying lead by Poisson thinning. Off
the exceptional event in \eqref{uniform} of probability $\epsilon_p$,
the two sets bracket the accepted set pathwise. Hence without
conditioning on that event,
\begin{equation}\label{sand}
 \E_w e^{-a_+ I_p}-\epsilon_p
 \le\PP_w(L_p(U,T,M))\le\E_w e^{-a_- I_p}+\epsilon_p .
\end{equation}

We claim that jointly
\begin{equation}\label{joint}
 (A_{p,T},I_p)\law(A_T,I_M),\qquad
 I_M=\int_{-M}^M e\,e^{-ey}\PP_B(y+S_U>x)\dd y ,
\end{equation}
where $\PP_B$ keeps $B_0$ fixed and $A_T$ is independent of $B_0$.
Let $m_p$ be the mass of \eqref{mu}, tending to
$m_*=\int_{-M}^M e\,e^{-ey}\dd y$. Draw $k\ge1$ independent pairs
$(s_i,y_i)$ from $\mu_p/m_p$ independently of the population. Set
$W_i=(b+y_i)e^{ps_i}$ and supply independent Poisson noises.
Since $V_s$ has density $v e^{-(b+y)v}$ at $b+y$, their tests
$G_i$ against the shared root satisfy for bounded continuous $f$
\[
 \E_w[f(A_{p,T})I_p^k]
 =m_p^k\E_w\left[f(A_{p,T})\prod_{i=1}^k G_i\right]
 \longrightarrow\E[f(A_T)I_M^k].
\]
Indeed for $U>0$ all sampled births precede $t_U$ with probability
tending to one by Lemma~\ref{levels}. Lemma~\ref{paths} gives
joint limiting supremum differences $y_i^*-x+S_U(B_i,B_0)$,
also immediate for $U=0$. The $y_i^*$ are independent with density
$e\,e^{-ey}/m_*$ on $[-M,M]$, independent of the motions and $A_T$.
Thus equality has probability zero and the limiting tests are
independent given $A_T,B_0$ with success probability $I_M/m_*$.
For $k=0$ use Lemma~\ref{pop}. Tightness follows from that lemma
and $0\le I_p\le m_p$. Polynomial approximation on a common bounded
interval for the second coordinate identifies all product tests
in any subsequential limit, proving \eqref{joint}.

Apply \eqref{joint} in \eqref{sand}, subtracting at most $r_M(U)$
from the limiting lower bound to pass to $L_p(U)$ by Lemma~\ref{cut}.
Send $T\to\infty$ using \eqref{uniform} and $A_T\law A$ independently
of $B_0$, then $\delta\downarrow0$ by bounded convergence. Both
the liminf and limsup of $\PP_w(L_p(U))$ lie between
$\E e^{-A I_M}-r_M(U)$ and $\E e^{-A I_M}$. As $M\to\infty$,
Tonelli gives
\[
 I_M\uparrow\E_B\int_{x-S_U}^\infty e\,e^{-ey}\dd y=e^{-ex}K_U.
\]
Hence the gamma Laplace transform gives limit
$\E(1+e^{-ex}K_U)^{-\alpha}$. Taking $U=0$ proves the assertion
for $Q_p$. For $U>0$,
\[
 0\le \PP_w(L_p(U))-H_p(w)\le\PP_w(\text{a loss by }t_U).
\]
Send $U\to\infty$ using Lemma~\ref{early} and bounded convergence.
\end{proof}

\begin{lemma}\label{finite}
Almost surely $1<K(B_0)<\infty$.
\end{lemma}

\begin{proof}
The supremum in \eqref{K} is nonnegative. At time one the expression
inside it is positive with positive probability given $B_0$. Choose $e/2<d<e-1$.
Brownian sublinear growth gives
$C_0=\sup_{u\ge0}[-\sqrt e B_0(u)-(e-1-d)u]<\infty$ almost surely.
The exponent is bounded by $C_0+\sup_{u\ge0}Z_u^*$, where
$Z_u^*=\sqrt e B(u)-du$. The mean-one martingale $\exp(2d Z_u^*/e)$
gives $\PP_B(\sup Z_u^*>r)\le e^{-2dr/e}$ for $r>0$ by Doob on
increasing finite horizons. Thus $\E_B e^{\sup Z_u^*}<\infty$
since $2d/e>1$, proving finiteness with $B_0$ fixed.
\end{proof}

\section{Integration over the root weight}\label{mixing}

\begin{lemma}\label{dom}
For small $p$ and all $-b<x\le0$,
$H_p(b+x)\le Q_p(b+x)\le12e^{2x}$.
\end{lemma}

\begin{proof}
Any $V_s>w=b+x$ forces eventual loss by almost sure convergence
for the countably many types. Start $D^-$ at one and increment
only at points of $\Pi$ with $\ell\le(1-p)D^-(s-)$. Each is
accepted by \eqref{accept} since $D^-\le Z$ inductively. Selection
ignores marks, so conditional on the unmarked points the selected
marks are independent with law $\nu$. The count $D^-$ is Yule
of rate $1-p$. By \eqref{yule} its births have the law of Poisson
points of intensity $E(1-p)e^{(1-p)s}\dd s$ conditional on a mixing variable
$E\sim{\rm Exp}(1)$, with independent marks. Thinning by $V_s>w$
and averaging over $E$ give
\[
 Q_p(w)\le\left[1+(1-p)\int_0^\infty e^{(1-p)s-wv}\dd s\right]^{-1}.
\]
On $2\le v\le3$, $(1-p)e^{-ps-xv}\ge e^{-2x}/6$ for $p\le1/2$.
This band carries at least half the mass of $J_p(b)=1$ eventually
by Lemma~\ref{levels}, proving the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Extend the integrand in \eqref{mix} by zero for $x\le-b$. By
Lemma~\ref{dom} it is bounded by $12e^x$ on the negative half-line
and $e^{-x}$ elsewhere. By dominated convergence,
Proposition~\ref{cond} and Tonelli, the limit of $e^b\rho(p)$ is
$\E\Phi(K(B_0))$, where for $k>0$ the substitution $t=k e^{-ex}$ gives
\begin{align*}
 \Phi(k)&=\int_{\R}e^{-x}(1+k e^{-ex})^{-1-1/e}\dd x\\
 &=\frac{k^{-1/e}}e\int_0^\infty t^{1/e-1}(1+t)^{-1-1/e}\dd t
 =k^{-1/e}
\end{align*}
since $\mathrm B(1/e,1)=e$. Lemma~\ref{finite} gives $0<C<1$
and \eqref{mix} gives the equivalent.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor}]
Fix $p\in(0,1)$ and $w>0$. By \eqref{comp} almost surely no
accepted rival has $V_s=w$. Put $h=w/2$. As in \eqref{hit}, Doob's
inequality from birth gives
\[
 \PP_\nu\left(\sup_{t\ge s}X_s(t)>h\right)
 \le(2/h)\E_\nu(V_s-h/2)_+=\frac{2}{hv}e^{-hv/2}.
\]
By \eqref{mean}--\eqref{comp} the expected number of accepted
rivals ever exceeding $h$ is at most
$2(1+wp/(1-p))J_p(h/2)/h<\infty$. The normalized root eventually
stays above $h$. Each of the finitely many remaining comparisons
eventually agrees with the strict order of the terminal weights.
Thus the leadership indicator converges almost surely to
$\I_{L_p(0)}$, also along successive birth times. Mixing over $w$
and using bounded convergence gives $\theta(p)=\PP(\mathcal E_p)$.

Its integral in \eqref{mix} uses $Q_p$ in place of $H_p$. By
Proposition~\ref{cond} and Lemma~\ref{dom} the same integration gives
$e^b\theta(p)\to\Phi(1)=1$. Permanent leadership implies eventual
leadership, so the conditional probability equals $\rho(p)/\theta(p)$.
Theorem~\ref{main} completes the proof.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}